\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathrsfs,amsmath,amssymb,amsthm,mathtools,esint}
\usepackage[letterpaper,textwidth=15.65cm,textheight=24.6cm,
            centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,array,booktabs,xurl}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={A strict asymptotic gain for the cube--crosspolytope distance},pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng},pdfsubject={Mathematics},pdfkeywords={Banach--Mazur distance, cube, crosspolytope, sign optimization, orthogonal matrices}}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi

\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\numberwithin{equation}{section}

\title[Cube--crosspolytope Banach--Mazur distance]{A strict asymptotic gain for the cube--crosspolytope distance}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{.78\linespacing\@plus.25\linespacing\@minus.12\linespacing}%
  {.28\linespacing}{\normalfont\normalsize\bfseries\raggedright}}
\makeatother

\date{}
\newcommand{\R}{\mathbb R}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\E}{\mathbb E}
\begin{document}
\begin{abstract}
For real normed spaces we prove $\liminf_{n\to\infty}d_{BM}(\ell_1^n,\ell_\infty^n)/\sqrt n\ge\sqrt{2/\pi}+10^{-8}$, answering Lassak and Szarek's question on optimality of the projection-constant lower bound in the negative. We also show that for every sequence of real orthogonal matrices with maximal entry tending to zero, two successive sign optimizations have a normalized mean return converging to a constant in $(0.8500758,0.8500759)$.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}
The cube and its polar crosspolytope are basic objects in finite-dimensional Banach space theory: their norms represent opposite extremes of aggregation of coordinates. The Banach--Mazur distance between them measures the optimal multiplicative distortion under invertible linear changes of coordinates. The problem is not simply to compare the two norms in their standard coordinates. One must optimize over all isomorphisms, and their behavior may change with the dimension. Xue \cite{Xue} developed explicit bounds and computational investigations; Kobos and Varivoda \cite{KV} subsequently established the exact distances $9/5$ in dimension three and $2$ in dimension four. These results illustrate the difficulty even at fixed small dimensions. In high dimension the order of growth is already known, and the remaining question is the leading constant, as formulated by Lassak and Szarek \cite{LS}.

Here we address the lower rather than the upper side of that question. The projection-constant estimate alone is essentially a one-stage sign-averaging estimate. To obtain a strict improvement one must force extra gain uniformly over the whole class of nearly extremal transformations, not just exhibit a large value for a particular orthogonal matrix. This leads to a second sign optimization and to a stability analysis which connects the diffuse orthogonal limit to general invertible matrices. The resulting strictly positive gain settles the optimality question for the lower constant; it does not determine the exact asymptotic distance.

Let $d_{BM}$ denote the multiplicative Banach--Mazur distance between real normed spaces of equal dimension, the infimum of $\|A\|\|A^{-1}\|$ over linear isomorphisms. The distance between $\ell_1^n$ and $\ell_\infty^n$, the normed spaces corresponding to the crosspolytope and cube, has order $\sqrt n$. As reviewed by Lassak and Szarek \cite[(47), (49)--(51)]{LS}, the classical projection constant of $\ell_1^n$ gives the asymptotic lower constant $\mu=\sqrt{2/\pi}$, whereas the upper constant is one. Their Problem 22 asks whether the former constant is optimal. The matrix formulation and random-sign averaging are also used by Xue \cite{Xue}; see Kobos--Varivoda \cite{KV} for small-dimensional distance results. We establish a strict universal asymptotic gain over $\mu=\sqrt{2/\pi}$.

For a real matrix $M$, let $\|M\|_{\infty\to1}=\max_{x,y\in\{-1,1\}^n} y^{\mathsf T}Mx$, and let $\|M\|_F$ denote the Frobenius norm. We use column vectors, and $\epsilon$ always denotes independent fair signs. A scalar or vector $G$ denotes a standard real Gaussian (independent coordinates in the vector case), distinct occurrences being independent when specified.

\begin{theorem}\label{main}
For real normed spaces,
\[
 \liminf_{n\to\infty}\frac{d_{BM}(\ell_1^n,\ell_\infty^n)}{\sqrt n}
 \ge\sqrt{2/\pi}+10^{-8}.
\]
\end{theorem}

The improvement is uniform over all invertible real matrices before taking the infimum. A related limit result concerns orthogonal matrices.
\begin{theorem}\label{diffuse}
Let $Q=Q_n$ be real orthogonal and suppose $\max_{i,j}|q_{ji}|\to0$. Let $I$ be an independent uniformly random coordinate. Then
\[
 (\epsilon_I,(Q^{\mathsf T}\sgn(Q\epsilon))_I)
 \ \Rightarrow\ (\xi,\mu\xi+\sqrt{1-\mu^2}\,G),
\]
where $\xi$ is a fair sign independent of $G$. Either sign may be used at each zero. The absolute first moment of the second coordinate also converges, so
\[
 \liminf_n\frac{\|Q\|_{\infty\to1}}n\ge
 \E|\mu+\sqrt{1-\mu^2}\,G|\in(0.8500758,0.8500759).
\]
In particular, for any sequence of real Hadamard matrices of increasing orders, the maximum sum of entries after independent row and column sign changes is at least $(0.8500758-o(1))n^{3/2}$.
\end{theorem}
Here the normalized mean return is that of an initial random column-sign choice, followed by choosing the optimal row signs and then the optimal column signs for those row signs. The limit concerns the mean return after these two optimizations. To deduce Theorem~\ref{main} for arbitrary invertible matrices, we establish a robust estimate.

\begin{theorem}\label{robust}
Let $Q$ be real orthogonal, $U$ any real $n\times n$ matrix with $|u_{ji}|\le n^{-1/2}$, and $T$ any real $n\times n$ matrix. Put
\[
 r^2=\max\{\|Q-U\|_F^2/n,\ 1-\|U\|_F^2/n\},\qquad
 d=\|T-Q\|_F/\sqrt n .
\]
Then, uniformly over these matrices as $n\to\infty$,
\[
 \frac{\|T\|_{\infty\to1}}n\ge
 0.822-57d-22r-41000r^2-o(1).
\]
\end{theorem}

In Section~\ref{sec:rows}, a one-row stability inequality and polar row compression reduce the main theorem to Theorem~\ref{robust}. Section~\ref{sec:smoothed} introduces the smoothed return and its covariance estimate; Section~\ref{sec:concentration} proves joint derivative bounds along the interpolation. Section~\ref{sec:detach} controls the dependence between each initial sign and its nonlinear returned coordinate through diagonal derivatives. Section~\ref{sec:interp} interpolates simultaneously to Gaussian inputs, Section~\ref{sec:endpoint} evaluates the limiting expectations, and Section~\ref{sec:constants} establishes the explicit numerical bounds.

\section{Row stability and simultaneous polar approximation}\label{sec:rows}
\begin{lemma}\label{rows}
If $v\in\R^n$ with $\|v\|_1\ge\sqrt n$ and $s=\|v\|_2\ge1$, then
\[
 \E|\langle v,\epsilon\rangle|\ge
 \mu+\frac12(1-1/s)-o(1),
\]
uniformly in $v$.
\end{lemma}
\begin{proof}
For $X=\langle v,\epsilon\rangle$, independence gives $\E X^2=s^2$ and
$\E X^4=3s^4-2\sum_i v_i^4\le3s^4$. Hölder's inequality in the form $\E|X|^2\le(\E|X|)^{2/3}(\E|X|^4)^{1/3}$ yields $\E|X|\ge s/\sqrt3\ge s/3$. This is enough for all $s\ge4$, since $4/3>\mu+1/2$. It remains to consider $1\le s\le4$.

Take any sequence of such rows with dimensions tending to infinity and order the absolute coefficients decreasingly, which does not affect the sign distribution. By subsequence extraction $s\to s_*$ and each fixed coefficient converges to $c_j\ge0$. Define $\sigma^2=s_*^2-\sum_{j\ge1}c_j^2\ge0$. For each fixed $J$, the head has $\ell_1$ norm at most $4\sqrt J$ by Cauchy--Schwarz, so the remaining $\ell_2$ norm is at least $(\sqrt n-4\sqrt J)/\sqrt{n-J}$ for large $n$. Passing to the limit for this fixed $J$ and then letting $J\to\infty$ proves $\sigma^2\ge1$.

The sign sum converges in distribution along the subsequence to
\[
 X_* = \sum_{j\ge1}c_j\epsilon_j+\sigma G,
\]
the independent series converging in $L^2$. For a fixed frequency $\theta$, every coefficient after the first $J$ is bounded by $4/\sqrt{J+1}$, and their squared sum by sixteen. For large $J$, expand their characteristic-function logarithms as $\log\cos x=-x^2/2+O(x^4)$; the total error is $O_\theta(1/J)$ since their fourth-power sum is bounded by their maximum square times the squared sum. Let $n\to\infty$ first in the head and tail second moment, and then $J\to\infty$. The characteristic function tends to that of $X_*$. The uniformly bounded second moments imply convergence of the absolute first moments as well.

Using $\sigma^2\ge1$, write the limiting law as $G_0+Z$, where $G_0$ is standard Gaussian, independent of the centered sign series plus a Gaussian of variance $\sigma^2-1$ denoted by $Z$. Set $w=s_*^2-1$. Then $\E Z^2=w$ and $\E Z^4\le3w^2$ by the independent fourth-moment expansion (and passage from finite truncations, whose tails have fourth moments bounded by three times their tail variances squared). For $H(z)=\E|G_0+z|$ one has $H(0)=\mu$, $H'(0)=0$ and $H''(z)=\mu e^{-z^2/2}$. Using $e^{-x}\ge1-x$ for $x\ge0$ and integrating twice gives
\[
 H(z)\ge \mu+\mu(z^2/2-z^4/24).
\]
When $0\le w\le2$ we obtain
\[
 \E H(Z)-\mu\ge\mu(w/2-w^2/8)
 \ge\mu\frac{w}{2+w}\ge\mu(1-1/s_*).
\]
The middle inequality follows after clearing the positive denominator, since the difference numerator is $w^2(2-w)$ up to a positive factor. For the last, $w=s_*^2-1$ and $s_*(s_*+1)\ge s_*^2+1=2+w$. When $w\ge2$, apply the preceding estimate to $\sqrt{2/w}\,Z$ of variance two, with the same fourth-moment property. Since $H$ is even and nondecreasing in $|z|$, the gain for $Z$ is at least $\mu/2$, greater than $3/8\ge(1-1/s_*)/2$ for $s_*\le4$. In the first case the coefficient $\mu$ is greater than $1/2$ as well. Every sequence of admissible rows with dimension tending to infinity has a subsequence satisfying the limiting bound. A failure of uniformity would supply a sequence violating it by a fixed positive margin, which is impossible by the same subsequence argument. This proves the lemma.
\end{proof}

Normalize any invertible $A:\ell_1^n\to\ell_\infty^n$ by scaling to $\max|A_{ij}|=1$, and set
\[
 U=A^{\mathsf T}/\sqrt n,\qquad M=\sqrt n A^{-1},\qquad
 c_n=\|M\|_{\infty\to1}/n.
\]
Then $U=M^{-\mathsf T}$ and $|u_{ji}|\le n^{-1/2}$. Since $\|A\|_{1\to\infty}=\max|A_{ij}|$, the normalized Banach--Mazur distance is the infimum of $c_n$ over such matrices. The row vectors $m_i,u_i$ satisfy $m_i\cdot u_i=1$ and consequently $\|m_i\|_1\ge\sqrt n$. Put $s_i=\|m_i\|_2$ and
\[
 e_n=\frac1n\sum_i2(1-1/s_i)\ge0.
\]
Lemma~\ref{rows} applied to each row with the same uniform remainder shows
\begin{equation}\label{first}
 c_n\ge n^{-1}\E\|M\epsilon\|_1\ge\mu+e_n/4-o(1).
\end{equation}

Write the left polar decomposition $M=S Q$, with $S$ symmetric positive definite and $Q$ orthogonal. Then $U=S^{-1}Q$. The identities
$S_{ii}=\langle m_i,q_i\rangle$ and $(S^{-1})_{ii}=\langle u_i,q_i\rangle$ and the Cauchy--Schwarz inequality for $S^{1/2}e_i$ and $S^{-1/2}e_i$ give
\[
 1\le S_{ii}\le s_i,\qquad
 1/s_i\le(S^{-1})_{ii}\le\|u_i\|_2\le1.
\]
Here the lower bound one on $S_{ii}$ follows from $S_{ii}(S^{-1})_{ii}\ge1$ and the last bound for the inverse diagonal. Set $T=\operatorname{diag}(s_i^{-2})M$, so each row is compressed and $\|M\|_{\infty\to1}\ge\|T\|_{\infty\to1}$. For each $i$,
\[
 \begin{aligned}
 \|T_{i,\cdot}-q_i\|^2
 &=1+s_i^{-2}-2s_i^{-2}S_{ii}\le1-s_i^{-2},\\
 \|u_i-q_i\|^2
 &=1+\|u_i\|^2-2(S^{-1})_{ii}\le2(1-1/s_i),\\
 1-\|u_i\|^2&\le1-s_i^{-2}\le2(1-1/s_i).
 \end{aligned}
\]
Thus the three quantities $\|T-Q\|_F^2/n$, $\|U-Q\|_F^2/n$ and $1-\|U\|_F^2/n$ are each bounded by $e_n$. In the notation of Theorem~\ref{robust}, $d,r\le\sqrt{e_n}$. The row scaling $s_i^{-2}$ thus converts the average defect directly into the normalized Frobenius bounds $d,r\le\sqrt{e_n}$.

Once Theorem~\ref{robust} is proved, it yields
\begin{equation}\label{second}
 c_n\ge0.822-79\sqrt{e_n}-41000e_n-o(1).
\end{equation}
If $e_n\ge4\cdot10^{-8}$, \eqref{first} gives $\mu+10^{-8}-o(1)$. Otherwise \eqref{second} gives
\[
 c_n\ge0.822-79(0.0002)-41000(0.0002)^2-o(1)
       =0.80456-o(1)>\mu+10^{-8}-o(1).
\]
The last strict comparison uses $\mu<0.798$. Both remainders are uniform in the original invertible matrix. Infimizing and taking the lower limit proves Theorem~\ref{main} subject to the robust estimate.

\section{The smoothed sign return}\label{sec:smoothed}
Fix $t>0$ and define
\[
 f(z)=f_t(z)=\E\sgn(z+tG),\quad
 a=\E f'(G)=\frac{\mu}{\sqrt{1+t^2}},\quad
 g(z)=f(z)-az,\quad b^2=\E g(G)^2.
\]
The scalar Gaussian smoothing gives $f'(z)=\mu t^{-1}e^{-z^2/(2t^2)}$. Integration against the Gaussian density gives the expression for $a$, and Gaussian integration by parts gives $\E Gf(G)=a$. To calculate $\E f(G)^2$, use independent Gaussian noises $G_1,G_2$ conditional on $G$. The Gaussian inputs $G+tG_1,G+tG_2$ have correlation $1/(1+t^2)$. For two standard Gaussian linear forms of correlation $\rho$, the probability of opposite signs is $\arccos(\rho)/\pi$ (the Gaussian sign identity): express them as projections of a rotationally invariant standard planar Gaussian onto two unit vectors making angle $\arccos(\rho)$. Consequently
\begin{equation}\label{ab}
 b^2=\frac2\pi\arcsin\frac1{1+t^2}-a^2.
\end{equation}
The scalar $g$ is odd and centered under the Gaussian, with $0\le b^2\le1$. All its positive-order derivatives are bounded for fixed $t$. For the diffuse theorem fix $t$ arbitrary and use $U=Q$. For the robust theorem fix $t=1/10$; then
\begin{equation}\label{constants}
 |f'|,|g'|\le8,\qquad |f''|=|g''|\le49.
\end{equation}
Indeed $\mu/t<8$, and $\mu t^{-2}\max_{x\ge0}xe^{-x^2/2}=\mu t^{-2}e^{-1/2}<49$. Since $0<a<8$ and $0\le f'<8$, the bound also holds for $g'$. Higher derivative bounds used below may depend on the fixed $t$.

In both cases $U$ has each row and column of Euclidean norm at most one, and $\lambda_n=\max_{ji}|u_{ji}|\to0$. In the robust case $\lambda_n\le n^{-1/2}$. Write
\[
 V(z)=Q^{\mathsf T}g(Uz),\qquad
 B(z)=DV(z)=Q^{\mathsf T}\operatorname{diag}(g'(Uz))U,
\quad Y=f(Q\epsilon),
\]
where $f,g$ act coordinatewise. Then $Q^{\mathsf T}Y=a\epsilon+Q^{\mathsf T}g(Q\epsilon)$. For the robust theorem we claim
\begin{equation}\label{trial}
 \frac{\|T\|_{\infty\to1}}n\ge
 \frac1n\E\|a\epsilon+V(\epsilon)\|_1-57d-8r.
\end{equation}
To prove it, we first bound the covariance of $Y$. For any fixed vector $c$, $\phi(\epsilon)=c^{\mathsf T}Y$ is centered, since it is odd under reversal of all signs. Write $D_l\phi$ for the half-difference at the two possible values of sign $\epsilon_l$. The Walsh expansion gives
\[
 \operatorname{Var}\phi\le\sum_l\E|D_l\phi|^2:
\]
each nonconstant Walsh coefficient enters the sum as its squared magnitude times the size of its index set. The half-difference equals the average partial derivative over the interval $[-1,1]$ at that coordinate, with the other signs fixed. Replacing this average by the derivative at the actual sign changes its value by at most $49\sum_j|c_j|q_{jl}^2$, since the average distance to either endpoint is one. The entrywise-squared matrix $(q_{jl}^2)$ is doubly stochastic, and hence its transpose is an $\ell_2$ contraction by Jensen's inequality rowwise and summation by columns. The vector of endpoint derivatives is $Q^{\mathsf T}\operatorname{diag}(f'(Q\epsilon))c$, of norm at most $8\|c\|_2$. Thus the half-difference vector has norm at most $57\|c\|_2$, pointwise, and $\E YY^{\mathsf T}\preceq57^2 I$.

Since $Y$ has all coordinates in $[-1,1]$, $\|T\|_{\infty\to1}\ge\E\|T^{\mathsf T}Y\|_1$ by maximizing the remaining sign vector. Replacing $T^{\mathsf T}$ by $Q^{\mathsf T}$ costs at most
\[
 n^{-1/2}\big(\E\|(T-Q)^{\mathsf T}Y\|_2^2\big)^{1/2}
 \le57\|T-Q\|_F/\sqrt n=57d
\]
after normalization by $n$. Finally replacing $g(Q\epsilon)$ by $g(U\epsilon)$ costs at most $8\|Q-U\|_F/\sqrt n\le8r$ by its Lipschitz bound, Cauchy--Schwarz and $\E\|(Q-U)\epsilon\|_2^2=\|Q-U\|_F^2$. This proves \eqref{trial}. The substitution errors in \eqref{trial} are controlled by the normalized Frobenius defects $d,r$.

\section{Derivative concentration in a simultaneous interpolation}\label{sec:concentration}
For $0\le s\le1$ put $Z=Z(s)=\sqrt s\,\epsilon+\sqrt{1-s}\,G$, where the two input vectors are independent. Its coordinates are independent, centered, variance one and have uniformly bounded absolute third moments. Define at this input
\[
 B_0=Q^{\mathsf T}\operatorname{diag}(g'(QZ))U,\qquad
 P=B_0-\E B_0,\qquad D=B(Z)-P .
\]
We show, uniformly in $s$,
\begin{equation}\label{conc}
 \frac1n\sum_{i,l}\E P_{il}^4=o(1),\qquad
 n^{-1}\E\|D\|_F^2\le
 \begin{cases}
 o(1),&U=Q\text{ in Theorem~\ref{diffuse}},\\
 2465r^2+o(1),&\text{in Theorem~\ref{robust}}.
 \end{cases}
\end{equation}

\subsection{Fourth moments of the centered derivative}
We first establish the fourth-moment bound for the centered entries in \eqref{conc}. For fixed $i,l$ put $c_j=q_{ji}u_{jl}$ and $\phi=c^{\mathsf T}g'(QZ)$. Its continuous gradient in the Gaussian variables has norm at most $C_t\|c\|_2$ by orthogonality and bounded $g''$. The vector of half-differences in the sign variables has the same type of pointwise bound. Indeed its endpoint derivative vector has norm at most $C_t\|c\|_2$; changing the varying input sign from the endpoint to the averaging interval changes the derivative by at most $C_t\sum_j|c_j|q_{jm}^2$ at coordinate $m$, by bounded $g'''$ and the factors $\sqrt s\le1$. The entrywise-squared doubly stochastic matrix again gives the bound in $\ell_2$. Tensorizing Gaussian Poincaré and the sign Walsh variance inequality over the independent variables proves $\operatorname{Var}\phi\le C_t\|c\|_2^2$. For Gaussian Poincaré one may use the Hermite expansion, where the integrated squared gradient multiplies each coefficient square by its degree. Apply the tensorized inequality again to $\widetilde\phi^2$ with $\widetilde\phi=\phi-\E\phi$. The Gaussian gradient of $\widetilde\phi^2$ is $2\widetilde\phi$ times the gradient of $\widetilde\phi$. For the sign half-differences the identity
\[
 D_m(\widetilde\phi^2)=(\widetilde\phi^++\widetilde\phi^-)D_m\widetilde\phi
\]
and $(\widetilde\phi^++\widetilde\phi^-)^2\le2((\widetilde\phi^+)^2+(\widetilde\phi^-)^2)$ give $\E|D_m(\widetilde\phi^2)|^2\le4\E[\widetilde\phi^2|D_m\widetilde\phi|^2]$, since $D_m\widetilde\phi$ is independent of that sign. The pointwise gradient and half-difference bounds on $\widetilde\phi$ then yield
\[
 \E \widetilde\phi^4\le(\E \widetilde\phi^2)^2+C_t\|c\|_2^2\E \widetilde\phi^2\le C_t'\|c\|_2^4.
\]
This is the estimate for $P_{il}$. Moreover
\[
 \|c\|_2^2=\sum_j q_{ji}^2u_{jl}^2\le\lambda_n^2,\qquad
 \sum_{i,l}\|c\|_2^2=\sum_j\sum_iq_{ji}^2\sum_lu_{jl}^2\le n.
\]
Summing the fourth moment estimates proves the first part of \eqref{conc}.

\subsection{The residual derivative}
The definition $D=B-B_0+\E B_0$ gives
\[
 \E\|D\|_F^2=\E\|(B-B_0)-\E(B-B_0)\|_F^2+\|\E B\|_F^2 .
\]
In the diffuse case $B=B_0$. In the robust case the first term is bounded by
\[
 \E\|B-B_0\|_F^2\le49^2\sum_j\|u_j\|^2\E|\langle u_j-q_j,Z\rangle|^2
 \le49^2\|U-Q\|_F^2,
\]
by \eqref{constants}, norm invariance under left orthogonal multiplication, the row norms and the covariance identity for $Z$.

For the mean term, replacing the independent coordinates of $Z$ by standard Gaussians one at a time gives
\[
 \E g'(u_j\cdot Z)=
 \frac{\mu}{\sqrt{t^2+\|u_j\|^2}}-a+o(1)
\]
uniformly in rows and $s$. Indeed, Taylor expansion of the scalar test function $g'$ to second order in each coordinate has matching constant, linear and quadratic expectations, and its summed remainder is bounded by $C_t\sum_l|u_{jl}|^3\le C_t\lambda_n$. The Gaussian evaluation of $\E f'(u_j\cdot G)$ follows by integrating its exponential formula. In the diffuse case all row norms equal one and the main term is zero. In the robust case let $x=\|u_j\|\in[0,1]$ and $t=1/10$. The main term is nonnegative and at most $8(1-x)$. To see this for $x\ge1/10$, use $\sqrt{t^2+x^2}\ge x\sqrt{t^2+1}$ to bound it by $a(1-x)/x\le8(1-x)$. For $x\le1/10$ its upper bound is $10\mu-a<7.2\le8(1-x)$, using $\mu<0.798$ and $a>0.793$, which follow from the elementary enclosure for $\pi$ in Section~\ref{sec:constants}. Thus summing the squared mean values gives a bound $64nr^2+o(n)$ because
\[
 \sum_j(1-\|u_j\|)^2\le\sum_j(1-\|u_j\|^2)\le nr^2.
\]
Now $\E B=Q^{\mathsf T}\operatorname{diag}(\E g'(UZ))U$, so its squared Frobenius norm is bounded by this same sum, using the row norms of $U$. Combining the two contributions gives $49^2+8^2=2465$ in \eqref{conc}.

\section{The dependence on the first chosen sign}\label{sec:detach}
Let $\xi$ be an independent vector of fair signs and let $\epsilon^{(i)}$ replace just $\epsilon_i$ by $\xi_i$. The pair $(\epsilon_i,V_i(\epsilon^{(i)}))$ has the same joint law as $(\xi_i,V_i(\epsilon))$. For every coordinate, the second derivative of $V$ along input coordinate $i$ has norm bounded by
\[
 \|g''\|_\infty\Big(\sum_j u_{ji}^4\Big)^{1/2}\le C_t\lambda_n
\]
by the column norm bound. Taylor expansion between the two possible sign values and $\E_{\xi_i}|\xi_i-\epsilon_i|=1$ therefore give
\begin{equation}\label{detach}
 \frac1n\sum_i\E|V_i(\epsilon)-V_i(\epsilon^{(i)})|
 \le\frac1n\sum_i\E|B_{ii}(\epsilon)|+o(1).
\end{equation}
In the diffuse case the last average is $o(1)$: the variance estimate of the previous section gives $\E P_{ii}^2\le C_t\lambda_n^2$, and the mean squared Frobenius residual in \eqref{conc} is $o(n)$.

For the robust case we require a quadratic, not merely linear, defect bound. Write
\[
 K_{jh}=\E[g'(u_j\cdot\epsilon)g'(u_h\cdot\epsilon)].
\]
Expanding $B_{ii}^2$, taking absolute values in the coefficients, and using $|u_{ji}u_{hi}|\le1/n$ and $\sum_i|q_{ji}q_{hi}|\le1$ gives
\[
 \frac1n\sum_i\E B_{ii}^2\le\frac1{n^2}\sum_{j,h}|K_{jh}|.
\]
Replace the coordinate signs by Gaussians in this two-variable smooth test. The Taylor terms through degree two agree, and the third-order error is bounded by $C_t\sum_l(|u_{jl}|+|u_{hl}|)^3=O_t(n^{-1/2})$ uniformly, since both rows have squared sum at most one and maximum entry at most $n^{-1/2}$.

Let $X=u_j\cdot G$, $Y=u_h\cdot G$, $\rho=u_j\cdot u_h$ and $A_0=(t^2+\|u_j\|^2)(t^2+\|u_h\|^2)$. Direct Gaussian integration, including singular covariances by continuity, yields
\[
 \operatorname{Cov}(g'(X),g'(Y))
 =\mu^2\big((A_0-\rho^2)^{-1/2}-A_0^{-1/2}\big).
\]
Indeed the constant $-a$ cancels from the covariance and the product of exponential factors in $f'$ has mean equal to the reciprocal square root of the determinant of the covariance matrix with $t^2I$ added, times $\mu^2$. Subtract the product of the individual means. Since $A_0-\rho^2\ge t^4$, the mean value theorem bounds this nonnegative difference by $\mu^2 \rho^2/(2t^6)\le320000\rho^2$ at $t=1/10$. The products of the two nonnegative means of $g'$ contribute after normalization at most
\[
 64\left(n^{-1}\sum_j(1-\|u_j\|)\right)^2\le64r^4 .
\]
Finally put $E=U-Q$. Then
\[
 \|UU^{\mathsf T}\|_F
 \le\|I\|_F+\|QE^{\mathsf T}\|_F+\|EQ^{\mathsf T}\|_F+\|EE^{\mathsf T}\|_F
 \le\sqrt n+2\sqrt n\,r+nr^2.
\]
The last inequality uses $\|EE^{\mathsf T}\|_F\le\|E\|_F^2$. Since $r\le2$ uniformly (both matrices have Frobenius norm at most $\sqrt n$), the normalized square of this bound is $r^4+o(1)$ uniformly. Consequently
\[
 n^{-1}\sum_i\E B_{ii}^2\le(64+320000)r^4+o(1),
 \qquad
 \frac1n\sum_i\E|B_{ii}(\epsilon)|\le600r^2+o(1).
\]
We used Cauchy--Schwarz and $64+320000<600^2$. This and \eqref{detach} quantify precisely the cost of separating the initial sign from the nonlinear part of its own returned coordinate.

\section{Interpolating all returned coordinates at once}\label{sec:interp}
For the two possible values of a sign let $\psi_+,\psi_-$ be real smooth functions with their first three derivatives bounded. With the independent sign vector $\xi$ above, set
\[
 J(z)=\sum_i\psi_{\xi_i}(V_i(z)),\qquad
 M_2=\max_{\pm}\|\psi_\pm''\|_\infty.
\]
We prove
\begin{equation}\label{interpolation}
 \frac1n\left|\E J(\epsilon)-\E J(G)\right|
 \le
 \begin{cases}
 o(1),&\text{in the diffuse case},\\
 2465 M_2r^2+o(1),&\text{in the robust case}.
 \end{cases}
\end{equation}
The joint dependence of all $n$ returned coordinates is handled by continuous interpolation from $\epsilon$ to $G$, using the derivative bounds of Section~\ref{sec:concentration}.

Use $Z(s)$ as before, and denote by $Z^{l,v}$ the vector in which just the sign $\epsilon_l$ has been replaced by $v\in[-1,1]$. For $0<s<1$, differentiation, integration by parts in $G_l$, and taking the half-difference of the derivative in the sign variable give
\begin{equation}\label{diffeq}
 \frac{d}{ds}\E J(Z)
 =\frac12\sum_l\E\left[
 \int_{-1}^1\partial_l^2J(Z^{l,v})\,\frac{dv}2
                         -\partial_l^2J(Z)\right].
\end{equation}
Specifically the term from differentiating $\sqrt{1-s}G_l$ is $-\E\partial_l^2J(Z)/2$ by Gaussian integration by parts. The sign term is $(2\sqrt{s})^{-1}\E[\epsilon_l\partial_l J(Z)]$. Conditional on the remaining coordinates and $G_l$, expectation over $\epsilon_l$ is the half-difference of the derivative at the two endpoints. This equals $\sqrt s$ times its second-derivative average over the sign interval, giving the first term on the right. At fixed dimension the bounded first derivatives of the test functions and bounded derivatives of $V$ justify differentiation on any closed subinterval of $(0,1)$ by dominated convergence. Continuity of expectations at the endpoints follows from integrability and at most linear growth in $Z$ for fixed dimension. Our subsequent estimates are uniform over $s$ and $v$, permitting integration over the whole interval.

Let $C_l(z)=\partial_l^2 V(z)=Q^{\mathsf T}(g''(Uz)\,(u_{jl}^2)_j)$, using coordinatewise multiplication. The chain rule gives
\begin{equation}\label{chain}
 \partial_l^2J(z)=\sum_i\left[
   \psi_{\xi_i}''(V_i(z))B_{il}(z)^2+
   \psi_{\xi_i}'(V_i(z))(C_l(z))_i\right].
\end{equation}
The column norm of $B$ is bounded by $C_t$, and $\|C_l\|\le C_t\lambda_n$ uniformly in $z,l$. Along each sign interval the change in the $V$ vector is at most $2C_t$, and the change of the $l$-th derivative vector $B_{\cdot l}$ is $O_t(\lambda_n)$, since the changed input coordinate has absolute increment at most two and the second derivative bound holds everywhere.

For the second term in \eqref{chain}, first change $\psi'$ at the varied point back to its value at $Z$. The resulting vector difference has norm $O_{t,\psi}(1)$ by the bound on $\psi''$ and the just-proved bound on the change of $V$. Multiplying by $C_l$ costs $O_{t,\psi}(\lambda_n)$ per column. For the other part keep the base vector $p_i=\psi_{\xi_i}'(V_i(Z))$ common to all $l$. The bounded third derivative of $g$ gives
\[
 \begin{aligned}
 \sum_l|\langle p,C_l(Z^{l,v})-C_l(Z)\rangle|
 &\le C_t\sum_j |(Qp)_j|\sum_l|u_{jl}|^3\\
 &\le C_{t,\psi}n\lambda_n .
 \end{aligned}
\]
Indeed the difference of $g''$ is bounded by $2\|g'''\|_\infty |u_{jl}|$, and $\sum_l|u_{jl}|^3\le\lambda_n\sum_lu_{jl}^2\le\lambda_n$. Also $\sum_j|(Qp)_j|\le\sqrt n\|p\|\le C_\psi n$. The same inequality holds if $v$ is integrated separately for each column, since the bound is pointwise. Summing over $l$ before taking norms yields an $O(n\lambda_n)$ bound, so the normalized contribution of the second term of \eqref{chain} to \eqref{diffeq} is $o(1)$.

For the first term of \eqref{chain}, replace the varied-point column of $B$ by the one at the base point. Its change is $O_t(\lambda_n)$, and both columns have bounded norm, so the normalized summed cost of changing their squares under $M_2$-bounded weights is $o(1)$ by Cauchy--Schwarz. It remains to bound
\[
 \frac1n\sum_{i,l}\E\big[B_{il}(Z)^2\,
      |\psi_{\xi_i}''(V_i(Z^{l,v}))-\psi_{\xi_i}''(V_i(Z))|\big].
\]
Write $B=P+D$ at the common base point. For the $P^2$ contribution, bounded $\psi'''$ and Cauchy--Schwarz give the upper bound
\[
 C_\psi\left(n^{-1}\sum_{i,l}\E P_{il}^4\right)^{1/2}
 \left(n^{-1}\sum_l\E\|V(Z^{l,v})-V(Z)\|^2\right)^{1/2}=o(1).
\]
The first factor tends to zero by \eqref{conc} and the second is bounded by the uniform column derivative norm. The $D^2$ contribution is bounded by $2M_2\E\|D\|_F^2/n$, since the differential test weight is at most $2M_2$. The mixed term $2PD$ under that same nonnegative test weight is bounded by twice the geometric mean of the two contributions and is $o(1)$, using the uniform boundedness of the residual bound. This shows that the normalized derivative in \eqref{diffeq}, including its factor $1/2$, is at most $o(1)$ in the diffuse case, and at most $2465M_2r^2+o(1)$ in the robust case. Integration over $s\in[0,1]$ proves \eqref{interpolation}.

\section{Evaluation at the Gaussian endpoint}\label{sec:endpoint}
In the diffuse case choose any fixed smooth compactly supported functions $\vartheta_\pm$ and set $\psi_\pm(v)=\vartheta_\pm(\pm a+v)$. Equation \eqref{detach} and its diffuse bound allow the average test of $(\epsilon_i,a\epsilon_i+V_i(\epsilon))$ to be replaced by the same average for $(\xi_i,a\xi_i+V_i(\epsilon))$, at a cost $o(1)$ by the bounded first derivatives. Then \eqref{interpolation} replaces the input of $V$ by $G$. Since $U=Q$, the coordinates of $QG$ are independent standard Gaussians and
\[
 V_i(G)=\sum_j q_{ji}g((QG)_j).
\]
The summands $g((QG)_j)$ are independent centered random variables with variance $b^2$ and bounded absolute third moments. Replacing them by independent Gaussians of that variance, Taylor expansion to second order in each scalar coefficient gives total error at most $C_{t,\psi}\sum_j|q_{ji}|^3=o(1)$ uniformly in $i$. The squared coefficient sum is one. Thus for fixed $t>0$ the limiting law tested by these functions is $(\xi,a\xi+bG)$.

To pass to the discontinuous sign function, note that each $(Q\epsilon)_j$ converges in law to a standard Gaussian uniformly across rows: their squared sums equal one, and the characteristic function product with maximum coefficient tending to zero admits the same quadratic expansion as in Lemma~\ref{rows}. Thus for fixed $t$ the bounded scalar function $|\sgn(x)-f_t(x)|^2$, continuous away from zero, has expectations converging uniformly to its Gaussian expectation. The limiting Gaussian has no atom at zero, so $\lim_{\delta\downarrow0}\limsup_{n\to\infty}\sup_j\mathbb P(|(Q\epsilon)_j|\le\delta)=0$. Orthogonality gives the normalized squared return error
\[
 \limsup_n n^{-1}\E\|Q^{\mathsf T}(\sgn(Q\epsilon)-f_t(Q\epsilon))\|_2^2
 \le\E|\sgn(G)-f_t(G)|^2.
\]
The right side tends to zero as $t\downarrow0$ by bounded convergence, because for $G\ne0$ the smoothed sign converges to the sign. By \eqref{ab}, $a\to\mu$ and $b^2\to1-\mu^2$. The convergence of smooth bounded tests now proves the joint limit in Theorem~\ref{diffuse}; tightness follows from the uniform mean squared bound on the second coordinate, which is exactly one for the unsmoothed returned vector, because $Q$ is orthogonal and the sign output has squared norm $n$. The same bound gives uniform integrability of its absolute first moment. The two-sign mean value is precisely $n^{-1}\E\|Q^{\mathsf T}\sgn(Q\epsilon)\|_1$, bounded by $n^{-1}\|Q\|_{\infty\to1}$. Its limit equals $\E|\mu+\sqrt{1-\mu^2}G|$ since $G$ is symmetric and independent of $\xi$.

For the robust case set $h=1/10$ in addition to $t=1/10$ and let
\[
 \Phi(v)=v f_h(v)\le|v|.
\]
The derivative formulas give $|\Phi'|\le1+\mu e^{-1/2}\le1.5$ and
$|\Phi''|=\mu h^{-1}|2-(v/h)^2|e^{-v^2/(2h^2)}\le16$. Start from \eqref{trial}, separate the signs in the absolute-value expectation via \eqref{detach} at cost $600r^2+o(1)$ (absolute value is $1$-Lipschitz), and lower-bound the resulting absolute values by $\Phi(\pm a+v)$ at the respective independent signs. Use these two functions for $\psi_\pm$ in \eqref{interpolation}. The interpolation cost is at most $16\cdot2465r^2+o(1)$. This gives the lower bound by the Gaussian test of $a\xi+Q^{\mathsf T}g(UG)$ adjusted by the stated costs.

At that endpoint replace $g(UG)$ by $g(QG)$ inside $Q^{\mathsf T}$. The mean absolute normalized coordinate change, weighted by the $1.5$-Lipschitz bound, is at most $1.5\cdot8r$. Next replace the outer $Q^{\mathsf T}$ by $U^{\mathsf T}$, keeping $g(QG)$ fixed. Its coordinates are independent centered with variance $b^2\le1$, so the same covariance and Frobenius calculation used in \eqref{trial} gives cost at most $1.5r$. Finally each coordinate $\sum_j u_{ji}g((QG)_j)$ can be replaced by $b\|Ue_i\|G$ with uniform error $o(1)$ by the third-order Taylor argument above and $\sum_j|u_{ji}|^3\le\lambda_n$. Replacing the latter by $bG$ costs at most $1.5r^2$ on average because
\[
 n^{-1}\sum_i(1-\|Ue_i\|)\le n^{-1}\sum_i(1-\|Ue_i\|^2)
 =1-\|U\|_F^2/n\le r^2,
\]
and $\E|G|\le1$. The independent sign can be taken positive in the final expectation since $\Phi$ is even and $G$ symmetric. Together the estimates give
\begin{equation}\label{robustF}
 \frac{\|T\|_{\infty\to1}}n\ge
 \E\Phi(a+bG)-57d-(8+12+1.5)r
 -(600+16\cdot2465+1.5)r^2-o(1).
\end{equation}
All errors tending to zero are uniform over the robust matrices: their entry bound is $n^{-1/2}$, row and column norms are at most one, $Q$ is orthogonal, $r$ is uniformly bounded, and $T$ appears only in the exact covariance-controlled error $57d$. The linear coefficient is less than $22$ and the quadratic coefficient is less than $41000$.

\section{Explicit constants}\label{sec:constants}
For $t,h\ge0$ define $s_0=\sqrt{b^2+h^2}$, where $a,b$ correspond to $t$ in \eqref{ab}, and interpret zero smoothing parameters by continuity. With $W=a+bG$, Gaussian integration by parts gives
\[
 \E[W f_h(W)]=a\E f_h(W)+b^2\E f_h'(W).
\]
The first of these expectations is the expected sign of $a+s_0G$, equal to $\mu\int_0^{a/s_0}e^{-x^2/2}\,dx$. The second is the Gaussian-integrated smoothing derivative $\mu s_0^{-1}e^{-a^2/(2s_0^2)}$. Thus with the notation $F(t,h)=\E[W f_h(W)]$,
\begin{equation}\label{F}
 F(t,h)=\mu\left(a\int_0^{a/s_0}e^{-x^2/2}\,dx+
                         \frac{b^2}{s_0}e^{-a^2/(2s_0^2)}\right).
\end{equation}
At $t=h=0$ it is the absolute first moment in Theorem~\ref{diffuse}; $b>0$ there, so the formula continues to this endpoint.

To certify the numerical constants, evaluate \eqref{F} with exact rational interval arithmetic. Use Machin's identity $\pi=16\arctan(1/5)-4\arctan(1/239)$, verified by the tangent addition formula and the angle ranges. For $0\le x\le1$, the alternating sums $\sum_{j=0}^m(-1)^jx^{2j+1}/(2j+1)$ are lower bounds for odd $m$ and upper bounds for even $m$. Orders $15,16$ at $1/5$ and $5,6$ at $1/239$ enclose $\pi$ between $3.14159265358979$ and $3.14159265358980$. For a positive rational $x$ and denominator $D_0=10^{18}$, the integer $k=\lfloor\sqrt{\lfloor D_0^2x\rfloor}\rfloor$ gives $k/D_0\le\sqrt x<(k+1)/D_0$. Apply this outward rounding to $\mu=\sqrt{2/\pi}$, $a$, and $s_0$. Compute $b^2$ by
\[
 b^2=1-(2/\pi)\arctan(t\sqrt{2+t^2})-a^2,
\]
since the indicated arctangent equals $\arccos(1/(1+t^2))$. Again use alternating orders $15,16$ for the arctangent. All interval operations use lower numerator and upper denominator for the lower bound on positive ratios, and the reverse for the upper bound, reversing endpoints when subtracting. The resulting intervals for $a/s_0$ are contained in $(0,2)$ for the two pairs of parameters here.

For $x\ge0$, the Taylor polynomials of degree $31$ and $32$ in $x^2/2$ bound $e^{-x^2/2}$ below and above respectively by the signed Lagrange remainder. Integrating the same finite polynomials from zero to $x$ bounds the integral in \eqref{F}; explicitly the integrated terms are
\[
 \frac{(-x^2/2)^j}{j!}\frac{x}{2j+1}.
\]
For the integral evaluate lower and upper polynomial bounds at the lower and upper endpoints of the interval for $a/s_0$ by monotonicity of the true integral. For the decreasing exponential evaluate the lower approximation at the upper endpoint and the upper approximation at the lower endpoint. The rational arithmetic with precisely these rules gives the outward enclosures
\[
 \begin{tabular}{ccc}
 \toprule
 $(t,h)$ & Lower bound & Upper bound\\
 \midrule
 $(1/10,1/10)$ & $0.82239$ & $0.82240$\\
 $(0,0)$ & $0.8500758$ & $0.8500759$\\
 \bottomrule
 \end{tabular}
\]
The strict outward enclosures use exact rational arithmetic. The first gives $F(1/10,1/10)>0.822$. Substitution into \eqref{robustF} proves Theorem~\ref{robust}, and the proof in Section~\ref{sec:rows} completes Theorem~\ref{main}.

For a real Hadamard matrix of order $n$, $Q=H/\sqrt n$ satisfies the diffuse hypothesis along any sequence of growing orders, and $\max_{x,y\in\{-1,1\}^n}y^{\mathsf T}Hx$ equals the maximum sum of entries after row and column sign changes. Theorem~\ref{diffuse} thus gives the stated $n^{3/2}$ lower bound along any such sequence, without assuming a particular Hadamard construction. The diffuse hypothesis cannot be removed in general: repeating a normalized order-two Hadamard block along the diagonal gives orthogonal matrices of even order for which the normalized $\infty$-to-$1$ norm is $1/\sqrt2$, since the norm of each block is $\sqrt2$ and the norm adds across the blocks. The universal gain follows from the robust theorem coupled with the row-defect estimate. The existence and value of the exact asymptotic Banach--Mazur limit, and effective dimension thresholds for this gain, are further questions for this approach.

\section*{Declaration of AI assistance}
OpenAI's ChatGPT was used extensively in the mathematical exploration, development of proofs, computational checks, literature review, and preparation of this manuscript. OpenAI Codex also assisted with proof checking and manuscript preparation. The authors directed the research and selected the results presented in this work. The authors take full responsibility for the mathematical claims and the final manuscript.

\end{document}